\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Adaptive search with many lies}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Adaptive Search with Many Lies and a Fixed Query Family},
  pdfkeywords={search with lies, adaptive queries, fractional covering, decision trees, feedback}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Adaptive Search with Many Lies\\and a Fixed Query Family}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A searcher can repeat any query from a fixed finite family that
separates $n$ candidates. An adversary may falsify at most $e$ replies.
With unit query costs, the optimal deterministic worst-case cost
is $e\Lambda+O(1)$. We give bounds for every $e$ and compute $\Lambda$
by a finite optimization. Assign each candidate a weight between zero
and one. For every query, some reply must disagree with candidates
of total weight at most one. Then $\Lambda$ is the largest possible
total weight. The replies need not describe a single candidate.
For $n\ge3$ the largest limiting ratio of fixed to adaptive cost is
$2(n-1)/3$. We classify all maximizers. For $n\ge5$ only the edge
cuts of paths attain the bound, up to relabeling, copies and constant
queries. The proof uses a divisible version of the game with a bounded
rounding error. We also determine all possible coefficients and give
exact finite costs for two families with unequal query prices.
\end{abstract}



\section{The cost of tolerating many lies}
Suppose the unknown object is a vertex of a tree. A query names
an edge and asks which component contains the object after the edge
is removed. If the list of queries is fixed in advance, every edge
must be used at least $2e+1$ times to guard against $e$ lies.
Indeed, only that edge distinguishes its two endpoints. Repeating every
edge $2e+1$ times also suffices, by majority vote. The fixed cost
is therefore $(n-1)(2e+1)$ on every tree with $n$ vertices.

The cost with feedback depends on the tree. On a path with $n\ge3$
vertices it is $3e+O_n(1)$. On a star it is exactly $ne+n-1$.
For ten vertices the ratio of fixed to adaptive cost
thus tends to $6$ on the path and to $1.8$ on the star.
We will show that the maximum degree determines the leading
coefficient on any tree. We will also show that even when arbitrary
finite-valued queries are allowed, no family on $n$ candidates
achieves a larger limiting advantage from feedback than the path.

\subsection{Model}
Let $X$ have $n\ge2$ elements. The available queries are maps
$f_j:X\to A_j$, $1\le j\le m$, with finite nonempty alphabets.
The joint map $f=(f_1,\ldots,f_m)$ is injective. A query can be
repeated, each time at the stated price. Given a fixed unknown $x$,
the reply to query $j$ may be any member of $A_j$. Each occurrence
of a reply other than $f_j(x)$ uses one of the $e$ allowed lies.
There is no restriction on when the lies occur.

Let $Q_e$ be the least worst-case cost of a correct deterministic
strategy and $F_e$ the least cost of a fixed list guaranteeing
identification. Initially every query costs one unit. A candidate
is \emph{viable} if it disagrees with at most $e$ replies.
On any legal history, stopping is safe exactly when one candidate
remains viable. Viable sets are nested. Any candidate viable at the
end of a finite history could have been fixed from the start.

\subsection{The coefficient and the largest gain}
Call $z\in\prod_j A_j$ a \emph{reply string}. It specifies one reply
to each query, irrespective of the number of calls. Set
\[
 D_z(x)=\{j:f_j(x)\ne z_j\},\qquad
 D(x,y)=\{j:f_j(x)\ne f_j(y)\}.
\]
Two finite optimizations will be used throughout. Define
\begin{align}
 \Lambda&=\max_{z}\ \max\left\{\sum_{x\in X}w_x:
   0\le w_x\le1,\quad
    \sum_{x:\,j\in D_z(x)}w_x\le1\quad(1\le j\le m)\right\},
       \label{eq:lambda}\\
 T&=\min\left\{\sum_j v_j:v_j\ge0,\quad
   \sum_{j\in D(x,y)}v_j\ge1\quad(x\ne y)\right\}.\label{eq:t}
\end{align}
The string in \eqref{eq:lambda} may lie outside $f(X)$.
For example, suppose the queries are the $n$ singleton membership
tests. The all-negative string permits every candidate to have
weight one. A truthful string allows total weight only two, since
its positive reply excludes every other candidate. Thus $\Lambda=n$,
although every specified candidate can be certified by just one
truthful reply. A query revealing the whole object also certifies
each candidate in one step but has $\Lambda=2$. Here certification
refers to noiseless answers.

\begin{theorem}[Cost of repeated lies]\label{thm:main}
For every finite separating family with unit prices and every
integer $e\ge0$,
\begin{align}
   (e+1)\Lambda-1 &\le Q_e\le e\Lambda+m,\label{eq:qmain}\\
   (2e+1)T &\le F_e < (2e+1)T+m.\label{eq:fmain}
\end{align}
In particular $Q_e/e\to\Lambda$ and $F_e/Q_e\to 2T/\Lambda$
as $e\to\infty$ with the entire family fixed.
\end{theorem}

\begin{theorem}[Largest limiting advantage of feedback]\label{thm:gain}
For $n\ge3$, over all finite separating families of unit-price queries
on $n$ candidates,
\[
                 \max_f \lim_{e\to\infty}\frac{F_e}{Q_e}
                    =\frac{2(n-1)}3 .
\]
For $n=3$ and $n\ge5$ the maximizing families are precisely the
edge cuts of a path. Here we identify queries inducing the same
partition, ignore constant queries and allow relabeling of candidates.
For $n=4$ the maximizers are the paths and the following families.
After relabeling, both partitions $1|2|34$ and $12|3|4$ are
present, and each further query preserves at least one of the
pairs $\{1,2\}$ and $\{3,4\}$. Here $1|2|34$ denotes the classes
$\{1\},\{2\},\{3,4\}$. For $n=2$ every family has ratio one.
\end{theorem}

The limit in Theorem~\ref{thm:main} concerns the average cost
per allowed lie. It does not assert convergence of $Q_{e+1}-Q_e$.
The upper bound on $Q_e$ has two ingredients. Dividing queries into
arbitrarily small portions allows a strategy to adjust to the
remaining budgets. A rounding argument then returns to whole queries,
losing at most one call per label. The lower bound will first be
proved as an integer covering inequality. It can be strictly stronger
than rounding up the left side of \eqref{eq:qmain}.

\Needspace{9\baselineskip}
\subsection{Related results}
Search with lies has been studied under several choices of allowed
questions and error rules \cite{pelc}. Rivest et al.~\cite{rivest}
study comparison search, including the regime of a fixed number
of errors with a growing search space. Spencer and Winkler
\cite{sw} analyze error thresholds for binary questions. In the
linked version of Dhagat, G\'acs and Winkler \cite{dgw},
Theorems~2--4 give exact bounds for fixed bit and cut questions
and for adaptive bit questions. Their Theorem~5 treats adaptive
cuts at error fractions below $1/3$. Pedrotti \cite{ped} studies
comparison strategies in this error-fraction model.

For graph edge queries, Dereniowski et al.~\cite{edge} give
strategies at every error fraction below $1/(\Delta+1)$ for maximum
degree $\Delta$. On a fixed tree their bound (Theorem~B.1 of the
preprint) is
\[
  \frac{\log n+e\log\Gamma}
       {\log(1+(\Gamma-1)/(\Gamma\Delta+1))},\qquad \Gamma>1.
\]
Taking $\Gamma=1+1/\sqrt e$ gives $(\Delta+1)e+O_n(\sqrt e)$.
The lower slope already follows by applying the bit adversary of
\cite{dgw} to a maximum-degree vertex and its neighbors. On these
vertices each nonconstant edge query tests a single neighbor.
Here we obtain a bounded additive remainder and optimize the ratio
over all separating families, including multiway queries.

Meng, Lin and Yang \cite{mly} and Frakn\'oi et al.~\cite{fml}
study questions of restricted size. We recover the known unit-price
singleton formula \cite[discussion after Theorem~4]{fml} and
compute its unequal-price version. Section~\ref{sec:spectrum}
also gives the coefficient for all membership questions of size
at most $k$ with $n,k$ fixed. We price the queries separately from
the penalties on wrong replies. For weighted constraints on the
lies themselves see \cite{cdm}.

The fixed-list bound uses the classical minimum-distance criterion
and rounding of a fractional multicover of pairs. For a related
binary multicover with distinct tests see Cui \cite{cui}.
Here the same test may be repeated.

For binary queries, Section~\ref{sec:teach} relates $\Lambda$ to
strong specifying sets \cite{bm} and two fractional measures
from exact learning \cite{agm}. Its reciprocal is a fractional
splitting parameter after adjoining all singleton tests.
Theorem~\ref{thm:main} gives this quantity an operational meaning
for the original family under repeated adversarial errors.
We make no claim of polynomial running time when $n$ varies.

\section{Divisible queries and the cost of rounding}\label{sec:game}
We first prove a comparison that allows positive prices $c_j$ and
several error budgets. In the ordinary model a false reply still
uses one error regardless of price.

\subsection{Two games}
Fix a resource vector $B\in[0,\infty)^p$. A reply $a\in A_j$
incurs penalty $\ell_j(x,a)\in[0,\infty)^p$ for candidate $x$,
zero exactly when $a=f_j(x)$. Viability means that the accumulated
penalty is at most $B$ coordinatewise. Let $Q(B)$ be the optimal
discrete worst-case cost. The usual model has $p=1$ and unit
penalty for every lie.

A \emph{divisible query} of type $j$ and mass $h>0$ costs $c_jh$.
The adversary returns masses $u_a\ge0$ summing to $h$, incurring
penalty $\sum_a u_a\ell_j(x,a)$ for $x$. A vector of masses is
a single reply, with no randomization. Take worst-case cost to be
the supremum over legal plays. Let $V(B)$ be its infimum over
winning deterministic strategies with a uniform finite bound on
the number of turns. Only replies leaving at least one viable
candidate need be handled.

Both games have finite value. Let $\delta$ be the minimum of
$\|\ell_j(x,a)\|_1+\|\ell_j(y,a)\|_1$ over all $a\in A_j$ and
$j,x,y$ with $f_j(x)\ne f_j(y)$. This is positive. Using each label
with integer mass $N>2\|B\|_1/\delta$ rules out simultaneous viability
of any pair, and $N$ ordinary calls per label do the same.
A cost bound gives a depth bound in the discrete game, so a minimum
exists by finiteness of the trees up to that depth.

\Needspace{9\baselineskip}
\begin{theorem}[Uniform comparison]\label{thm:buffer}
Put $C=\sum_j c_j$ and $R=\sum_j c_j(|A_j|-1)$. Then
\begin{equation}\label{eq:compare}
       -R<Q(B)-V(B)\le C,\qquad V(tB)=tV(B)\quad(t>0).
\end{equation}
The constants are sharp for vector penalties, even for prescribed
prices and alphabet sizes at least two.
\end{theorem}

\begin{proof}
Scaling every mass and reply by $t$ and undoing that scaling inside
the strategy gives homogeneity in both directions.

\lead{Simulating divisible queries}
Start with a finite-cost winning divisible strategy. Keep unused
reply mass separately for each label and symbol. To supply a request
$(j,h)$, use the mass stored for $j$ and make whole calls of type $j$
until at least $h$ is available. Each actual reply adds one unit to
its symbol. Consume exactly $h$ in a prescribed order, splitting
units if necessary, and report those masses to the strategy.
The unused total at each label is less than one after each turn.

Every virtual penalty is bounded by its actual counterpart, because
no portion of a reply is used twice and penalties are nonnegative.
Thus every actually viable candidate is virtually viable. The
simulation is legal and its final answer is correct. Actual cost is
virtual cost plus the price of unused mass, less than $C$ extra.
Taking the infimum proves the upper bound.

\lead{Simulating whole queries}
Start with an optimal discrete tree. For a requested label $j$,
if any stored symbol of that label has mass at least one, emit it
and subtract one unit. Otherwise request a divisible query of mass
one, store its histogram and repeat until a symbol can be emitted.
Fix an order to break ties. The total stored at $j$ is integral.
Just before any new request it is at most $|A_j|-1$, since then
each entry is below one. After the last request and the emission
it is still at most $|A_j|-1$. An emission with no new request
only decreases the total. Thus every virtual step takes at most
$|A_j|$ actual turns and the final extra cost is at most $R$.
Again the actual viable set lies in the virtual one. This gives a
divisible strategy with cost at most $Q(B)+R$.

\lead{Strictness}
Fix an optimal discrete tree for $B$, including the one-step
extensions of its internal histories by replies illegal at $B$.
Whenever a candidate is infeasible at any of these finitely many
histories, some accumulated penalty strictly exceeds its budget
coordinate. All these strict violations persist at $tB$ for some
common $t>1$, including violations in coordinates of budget zero.
Thus the same histories are legal, the same candidates survive at
each, and the tree still wins. The comparison just proved gives
\[
      tV(B)=V(tB)\le Q(tB)+R\le Q(B)+R.
\]
Since $n\ge2$ and prices are positive, $Q(B)+R>0$, so the desired
inequality is strict.

\lead{Sharpness}
Take $X=\prod_j A_j$ with coordinate queries and a separate resource
for each pair $(j,a)$. A false reply $a$ to $j$ consumes one unit
of that resource only. Then
\[
 Q(B)=\sum_j c_j\Big(1+\sum_a\lfloor B_{ja}\rfloor\Big),
 \qquad V(B)=\sum_j c_j\sum_a B_{ja}.
\]
For the upper bounds, exceed the indicated sum of counts or masses
on each coordinate. Some symbol then exceeds its budget and must
be truthful. For the reverse bounds, on each coordinate exhaust
the indicated count or mass of each symbol in a fixed order before
repeating a fixed symbol forever. A request crossing a threshold
can split its mass. Until a coordinate crosses its threshold, all
its values remain possible. Afterwards at least the repeated symbol
remains possible. Independence of the coordinates forces every
threshold to be crossed. Integer budgets attain $C$, while
$B_{ja}=1-\varepsilon$ for all $j,a$ gives a difference tending
to $-R$ as $\varepsilon\downarrow0$.
\end{proof}

\subsection{Changing the direction of the budget}
Define $L_{xk}=\max c_j/\ell_{j,k}(x,a)$, with the maximum over
$j,a$ having positive denominator and an empty maximum set to zero.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:lip}
For all budgets $B,B'$,
\[
 |V(B')-V(B)|\le\sum_{x,k}L_{xk}|B'_k-B_k|.
\]
Consequently $B_t/t\to b$ implies $Q(B_t)/t\to V(b)$ as
$t\to\infty$, including when some coordinates of $b$ vanish.
\end{proposition}
\begin{proof}
First let $B'=B+d$ with $d\ge0$. Run an optimal discrete strategy
for $B$ and keep the discarded penalties $s_{xk}$, initially zero. Discard
a reply and repeat the call if some $x,k$ satisfy $s_{xk}<d_k$
and the reply charges this coordinate positively. On discarding,
update \emph{all} the discarded penalties. Otherwise forward the reply.
If a forwarded penalty for $x,k$ is ever positive, at least $d_k$
has already been discarded there. Thus every candidate viable for
$B+d$ is viable in the virtual history for $B$.

Charge each discard to one witnessing pair $x,k$. Before the last
charge to that pair the earlier charges cost at most $L_{xk}d_k$
in total. The last costs at most $c_{\max}=\max_j c_j$. Finiteness
of the positive penalty list ensures termination. Applying this
bound to $tB,td$, dividing by $t$ and using \eqref{eq:compare}
removes the last-charge terms. For general $B,B'$ bracket them by
their coordinatewise minimum and maximum and use monotonicity.
The limit follows by homogeneity and \eqref{eq:compare}.
\end{proof}

For rational data this comparison gives a certified approximation
even without a closed formula. An optimal discrete tree for $tB$ can
be found by enumerating trees up to depth
$\lfloor NC/\min_jc_j\rfloor$, with $N$ chosen as above for $tB$.
The interval
\[
   \left[(Q(tB)-C)/t,\ (Q(tB)+R)/t\right]
\]
contains $V(B)$ and has width $(C+R)/t$.

\section{Computing the coefficient}\label{sec:proof}
\subsection{An integer bound from a prescribed reply string}
Return to unit prices and ordinary substitutions. We allow each
candidate $x$ its own integer budget $e_x\ge0$. This is the vector
game with a separate resource for each candidate and a false reply
for $x$ charged to its resource alone. Write $Q(\boldsymbol e)$ for
the resulting value and set $d_x=e_x+1$. For a reply string $z$ put
\begin{equation}\label{eq:integer}
 K_z(d)=\min\left\{\sum_j u_j+\sum_x s_x:
   s_x+\sum_{j\in D_z(x)}u_j\ge d_x\quad(x\in X),\
                 u_j,s_x\in\mathbb Z_{\ge0}\right\}.
\end{equation}
The variable $s_x$ covers only row $x$. It is an accounting device,
not an available query. Write $W(h)$ for \eqref{eq:lambda} with
objective $\sum_x h_xw_x$ for $h\ge0$. In particular
$W(\mathbf1)=\Lambda$.

\begin{lemma}\label{lem:cover}
For $d=\boldsymbol e+\mathbf1$,
\[
 Q(\boldsymbol e)\ \ge\ \max_z K_z(d)-1\ \ge\ W(d)-1 .
\]
\end{lemma}
\begin{proof}
Give each candidate $d_x$ tokens and remove a token at each
disagreement, eliminating it at zero. Fix $z$ and an optimal tree.
Follow $z$ up to, but excluding, the first call on which the proposed
reply would leave at most one candidate. A bounded winning tree
must reach such a call. Let $l$ be the length of the legal prefix.

If the proposal leaves no survivor, the prefix and that hypothetical
call cover all demands. Then $K_z(d)\le l+1$ and the legal prefix
already gives $Q(\boldsymbol e)\ge l$. Otherwise let $x$ be the sole
proposed survivor and let $r$ be its token count \emph{before} the call.
The prefix, the proposed call and at most $r$ private units for $x$
give $K_z(d)\le l+1+r$.

In the latter case, choose any other candidate $y$ still viable at
the end of the prefix. Starting with the pending call, answer as $y$.
During the next $r-1$ calls, $x$ loses at most $r-1$ tokens and
$y$ loses none. At least one more call is necessary, even for $r=1$.
Hence $Q(\boldsymbol e)\ge l+r$. This proves the first inequality.
For fixed $z$, the dual of the real relaxation of \eqref{eq:integer}
is the program for $z$ in $W(d)$. The private columns give the
individual caps $w_x\le1$. Maximizing over $z$ proves the second
inequality.
\end{proof}

\Needspace{10\baselineskip}
\begin{example}[An integer improvement]\label{ex:triangles}
Split six objects into two triples. The six questions ask about
membership in each pair contained in a triple. Here $\Lambda=3$.
Weights $1/2$ and all negative replies suffice. If the total were
greater than three, a positive reply could never be used, since
the queried pair has weight at most two. The three negative-reply
constraints on each triple then bound its total by $3/2$.

For common demand $d=e+1$, the all-negative string requires
$2\lceil 3d/2\rceil$ units in \eqref{eq:integer}. Each unit covers
at most two demands in one triangle. Give every pair $\lfloor d/2\rfloor$
copies and, for odd $d$, give two distinct pairs in each triangle
one extra copy each. Thus for even $e$ the integer bound gives
$Q_e\ge 3(e+1)$, one more than \eqref{eq:qmain} alone.

There is also a direct argument for this example that works for
either parity. The first negative reply leaves four candidates
with all $e+1$ tokens. Restrict to any three of them. Each remaining
binary question admits a majority reply on the triple, so the
three unit weights are feasible in \eqref{eq:lambda} on that
restriction. Lemma~\ref{lem:cover} forces at least $3(e+1)-1$
further calls. The point of the integer bound is that it can detect
an improvement without analyzing the first move.
\end{example}

\subsection{A strategy that adapts to the residual budgets}
We give the upper bound in a slightly more general form. A unit of
\emph{cost} spent on query $j$ with reply $a$ consumes an amount
$\rho_{ja}(x)\in[0,1]$ from the scalar reserve of candidate $x$.
The rate is zero exactly on truthful replies. One discrete call
costs $c_j$ and consumes $c_j\rho_{ja}(x)$, while a divisible
call of cost $s$ and reply proportions $p_a$ consumes
$s\sum_a p_a\rho_{ja}(x)$. Assume
\begin{equation}\label{eq:pair}
 \text{for each }x\ne y\text{ there exists }j
 \text{ with }\rho_{ja}(x)+\rho_{ja}(y)\ge1
                         \quad\text{for every }a\in A_j .
\end{equation}
For initial reserves $h_x\ge0$, let
\[
 W_\rho(h)=\max_z\ \max\left\{\sum_x h_x w_x:
      w\in[0,1]^X,\ \sum_x w_x\rho_{j,z_j}(x)\le1
                      \quad(1\le j\le m)\right\}.
\]
With separate resources this is a case of Section~\ref{sec:game}.
Ordinary unit-price substitution gives $W_\rho=W$. Unequal prices
with a fixed penalty of one per lie need not satisfy these rate
conditions.

\begin{theorem}\label{thm:rate}
Under \eqref{eq:pair} the divisible value at reserves $h$ equals
$W_\rho(h)$. For ordinary unit-price lies this gives
\[
      W(\boldsymbol e+\mathbf1)-1
         \le Q(\boldsymbol e)\le W(\boldsymbol e)+m .
\]
\end{theorem}
\begin{proof}
\lead{Lower bound}
Fix maximizing $z,w$ and any winning divisible strategy. Answer
each request entirely with $z_j$ until the first request on which
doing so would leave at most one viable candidate. This request
exists by the uniform bound on the number of turns.

Within that request, allocate the largest initial portion to $z_j$
that still leaves two or more candidates viable. The portion may be
zero. It exists by continuity of the reserves and closedness of
viability. At this point at most one reserve is strictly positive,
since two positive reserves would allow a longer portion.
Write $A$ for the cost so far, including this portion, and $r$ for
the largest remaining reserve. The weighted sum of positive parts
decreased by at most $A$ by feasibility of $z,w$. The remaining weighted sum is at most
$r$, since $w_x\le1$. Thus $W_\rho(h)\le A+r$.

Choose a candidate $x$ with reserve $r$ and a different viable $y$.
Assign the rest of this request and all later replies truthfully
for $y$. The two portions constitute a single legal histogram.
Candidate $y$ survives, and $x$ cannot be eliminated at additional
cost at most $r$, since every rate is at most one. Winning therefore
costs more than $A+r$ on this play. Taking the infimum gives the
lower bound.

\Needspace{11\baselineskip}
\lead{Smoothed potential}
For the current viable set $S$, define
\[
 H_S(w)=\max_j\min_{a\in A_j}\sum_{x\in S}w_x\rho_{ja}(x),
 \qquad
 P_S=\operatorname{conv}\{w\in[0,1]^S:H_S(w)\le1\}.
\]
Before taking the convex hull we have precisely the union of the
reply-string polytopes on $S$. Taking the hull preserves maxima
of linear objectives. If $S'\subseteq S$, extending vectors of
$P_{S'}$ by zero gives vectors of $P_S$.

For $\alpha>0$ and current nonnegative reserves $r$ on $S$, let
\[
 U_S(r)=\max_{w\in P_S}
 \left\{(r+2\alpha\mathbf1)\cdot w-\tfrac{\alpha}{2}\|w\|_2^2\right\}.
\]
The compact convex domain and strict concavity give a unique
maximizer $w$. When $|S|\ge2$ it satisfies $H_S(w)\ge1$.
Indeed, if $H_S(w)<1$, then $w$ belongs to the original union and
has strict slack in this inequality. By continuity we could increase
any coordinate below one slightly while staying in that union.
The objective would increase, even if the corresponding reserve were
zero. If all coordinates equal one, \eqref{eq:pair} precludes
$H_S(w)<1$. This argument does not assume a general point of the
convex hull belongs to the union.

\lead{Choosing the next query}
Choose a maximizing $j$ in $H_S(w)$ and request mass $s/c_j$, at
cost $s$. Any histogram gives a debit vector $v$ with
$w\cdot v\ge s$ and $\|v\|_2^2\le ns^2$.
For the new viable set $S'$ extend the new optimizer $u$ by zero.
The old objective at $u$ is at most its value at $w$ minus
$\alpha\|u-w\|_2^2/2$, by first-order optimality on $P_S$.
Subtracting $u\cdot v$ and using
$(w-u)\cdot v\le\alpha\|u-w\|_2^2/2+\|v\|_2^2/(2\alpha)$ yields
\begin{align*}
 U_{S'}((r-v)|_{S'})
  &\le U_S(r)-w\cdot v+\frac{\|v\|_2^2}{2\alpha}\\
  &\le U_S(r)-s\left(1-\frac{ns}{2\alpha}\right).
\end{align*}
The zero extension handles all candidates lost on the same reply.

Choose $s=\alpha^2$ and $0<\alpha<2/n$. The potential is
nonnegative and initially at most $W_\rho(h)+2\alpha n$.
Thus the number of turns is uniformly bounded for each $\alpha$,
and the worst cost is at most
\[
                \frac{W_\rho(h)+2\alpha n}{1-n\alpha/2}.
\]
Letting $\alpha\downarrow0$ gives the required upper bound in the
divisible game. The discrete inequalities follow from
Theorem~\ref{thm:buffer} and Lemma~\ref{lem:cover}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Homogeneity of $W$ gives \eqref{eq:qmain}. A fixed list corrects $e$
lies exactly when the two records of any distinct candidates have
Hamming distance at least $2e+1$. At smaller distance we can divide
their differences between the two candidates to make a common
received word. At distance at least $2e+1$ the triangle inequality
rules it out. Dividing the query counts by $2e+1$ gives feasibility in
\eqref{eq:t}. Conversely, round each entry of $(2e+1)v$ up for an
optimal $v$. The increase is strictly less than $m$, proving
\eqref{eq:fmain}. Two candidates of weight one, answering as one
of them, show $\Lambda\ge2$, so the claimed ratios follow.
\end{proof}

\section{What the optimization measures}
\subsection{Truthful and inconsistent strings}\label{sec:teach}
For a string $z$, let $H_z$ be the minimum of $\sum_j v_j$ over
$v\ge0$ with
$\sum_{j\in D_z(x)}v_j\ge1$ for every $x$ with $f(x)\ne z$.
An empty family of constraints has optimum zero. Then
\begin{equation}\label{eq:spec}
            \Lambda=\max_z\big(H_z+\mathbf1_{\{z\in f(X)\}}\big).
\end{equation}
Indeed in the dual of $H_z$ each row weight is already at most one,
since every included row disagrees somewhere. For a truthful string
the matching row contributes one more unit independently. This also
follows by eliminating the private variables in the real relaxation
of \eqref{eq:integer}. For an unmatched row a private unit can always
be replaced by one unit of a query on which the row disagrees.

In particular, $T_x=H_{f(x)}$ is the fractional cost of certifying
the specified object $x$ against all others. Hence
\[
             1+\max_x T_x\le\Lambda\le 2T.
\]
The first bound is an equality exactly when some maximizing string
is truthful. The second follows from Theorem~\ref{thm:main} and
$Q_e\le F_e$. On singleton tests the first bound is two and the
coefficient is $n$. This difference is the cost of coping with
strings that do not represent any candidate.

For binary queries the constraints defining $H_z$ are the fractional
version of strong specification in Bshouty and Makhoul \cite{bm}.
The fractional extended teaching dimension of Arunachalam, Gilani
and Mande \cite[Definition~4.7]{agm} instead allows one exceptional
row. More explicitly, for each $z$ minimize the fractional cost of
covering the disagreements of all but one row, choosing that row
freely, then maximize over $z$. Denote the result by $\mathrm{fETD}$.
A fractional version of the one-coordinate argument of
\cite[Lemma~2]{bm} gives
\[
              \mathrm{fETD}\le\Lambda\le\mathrm{fETD}+1 .
\]
For a truthful string the exceptional row must be the matching
one. For an inconsistent string a unit on any query disagreeing
with the exception restores its constraint. The upper difference
of one is attained on singleton tests. The negative string requires
$n-1$ tests even fractionally after allowing one exception, and
any $n-1$ of the tests distinguish all rows.

\lead{A distributional description}
For a distribution $\mu$ on $X$, put
$b_f(\mu)=\max_j\min_{a\in A_j}\mu\{x:f_j(x)\ne a\}$.
Then
\begin{equation}\label{eq:split}
 \frac{1}{\Lambda}=\min_{\mu}
       \max\{\|\mu\|_\infty,b_f(\mu)\}.
\end{equation}
Indeed, for weights $w=t\mu$ the largest feasible $t$ is the
reciprocal of this maximum. A distribution uniform on two
candidates shows that we can restrict to $\|\mu\|_\infty\le1/2$.

For binary queries, the fractional splitting parameter
$\mathrm{f}\gamma$ of \cite[Definition~4.5]{agm} minimizes $b_f(\mu)$
over distributions with this restriction. Let $f^+$ be the family
obtained by adjoining every singleton test. Each added test for $x$
has smaller side of mass $\mu(x)$, so
\[
       1/\Lambda(f)=\mathrm{f}\gamma(f^+).
\]
Adjoining singletons leaves $\Lambda$ unchanged even for general
alphabets, since each new test admits a negative reply by $w_x\le1$.
The augmentation matters in the identity with $\mathrm{f}\gamma$.
For the $n-1$ leaf tests of a star, $\Lambda=n$ by the all-negative
string. But $\mathrm{f}\gamma(f)=1/(2(n-1))$, since at least half
the probability must lie on the leaves, and we may distribute
exactly half equally among them. Thus $\mathrm{f}\gamma(f)\ne1/\Lambda(f)$
for $n>2$. Adding the center test also changes $T$ from $n-1$ to
$n/2$ for $n>2$. Each leaf test was necessary to separate its leaf
from the center, whereas with all singleton tests we may use weight
$1/2$ on each and sum the pair constraints to see optimality.

\lead{Computation without enumerating strings}
For each fixed $z$ a maximizing vertex in \eqref{eq:lambda} is
determined by $n$ independent equations drawn from
\[
 w_x=0,\quad w_x=1,\quad
          \sum_{x:f_j(x)\ne a}w_x=1\qquad (j,\ a\in A_j).
\]
Enumerate such systems and keep a solution in the unit cube if
every query has some reply with disagreeing mass at most one.
The largest retained sum is $\Lambda$. There are at most $2^n$
distinct coefficient rows for the subset sums. In particular the procedure is polynomial
in the input length for fixed $n$. By Cramer's rule the reduced
denominator divides the absolute determinant of some nonsingular
$n$ by $n$ zero-one matrix.

\subsection{Which coefficients occur?}\label{sec:spectrum}
\begin{theorem}\label{thm:spectrum}
As the finite family and the number of candidates vary, the possible
values of $\Lambda$ are exactly the rationals in $[2,\infty)$.
For binary queries the possible values are $2$ and the rationals in
$[3,\infty)$. More precisely, for all membership queries of sets
of size at most $k$ on $n\ge3$ candidates, $1\le k\le n$,
\[
                       \Lambda=\max\{3,n/k\}.
\]
\end{theorem}
\begin{proof}
We have proved rationality and the lower bound two. To realize
$n/k>2$ with general alphabets, for each $k$-subset $A$ offer a query
that names the object if it lies in $A$ and otherwise returns a
common outside symbol. Weights $1/k$ and the outside replies suffice.
If the total mass is greater than two, a compatible reply class
must have mass greater than one, so only the outside class can work.
Each $k$-subset then has weight at most one. Averaging gives the
upper bound $n/k$. A single query naming the object realizes two.

For binary queries any three candidates of weight one admit a
majority reply to every query. With $n=2$ the value is two. For the
specified membership family, weights $1/k$ with negative replies
give the additional lower bound $n/k$. Suppose a feasible vector
has total mass greater than three. If some set of size at most $k$
has weight greater than one, take an inclusion-minimal such set.
Its weight is at most two by the individual caps. Its complement
therefore has weight greater than one as well, making both replies
impossible. Averaging the bound on all $k$-subsets finishes the
proof, since every rational at least three can be written as $n/k$.
\end{proof}

\section{The extremal role of paths}\label{sec:extreme}
Call a triple \emph{separated} by one query if its three replies
are distinct. The proof divides into families where some triple
cannot be separated in this way and those where every triple can.

\subsection{A bound from separated triples}
By linear programming duality in \eqref{eq:t}, $T$ is the largest
weight of a packing of unordered pairs, with nonnegative weights
$y_{xy}$ and total weight at most one on the pairs cut by each query.
Here a query cuts a pair if its two replies differ. Every individual
weight is at most one.

\begin{lemma}\label{lem:triples}
If every triple is separated by some query, then $T\le n/2$.
Moreover, if $T=n/2$, in any optimal packing the pairs of weight
greater than $1/2$ form a perfect matching.
\end{lemma}
\begin{proof}
Call these pairs heavy. Two heavy pairs cannot meet, since a query
separating their three endpoints would cut both. For nonempty
$U\subseteq X$ put $\delta_U=1$ if the heavy pairs internal to
$U$ leave any vertex of $U$ uncovered, and put $\delta_U=0$ otherwise.
We claim that the weight internal to $U$ is at most
$(|U|-\delta_U)/2$.

For one or two vertices the claim follows from the definition and
the individual bound. Suppose $|U|\ge3$. If $U$ has a heavy pair,
choose a triple containing it and, when possible, an uncovered
vertex. Partition $U$ by a query separating this triple. The two
endpoints have lost their partners in their respective classes.
An uncovered third vertex stays uncovered in a third class. Thus
the sum of the class deficits is at least $2+\delta_U$.
Without any heavy pair, separating an arbitrary triple gives the
same inequality. Apply induction inside the classes and add at
most one for the crossing pairs. This proves the claim, and $U=X$
gives both conclusions.
\end{proof}

\subsection{When the fractional fixed cost is largest}
Always $T\le n-1$. Starting with one class, we may keep choosing
a query splitting some unresolved class until all classes are
singletons. This needs at most $n-1$ queries.

\begin{lemma}\label{lem:tree}
We have $T=n-1$ exactly for the edge cuts of a tree on $X$, with
constant queries and copies ignored. For such a family
\[
                         \Lambda=\Delta+1,
\]
where $\Delta$ is the maximum degree of the tree.
\end{lemma}
\begin{proof}
If $T=n-1$, every nonconstant query has two classes. Starting
the preceding construction with three or more would give a smaller
design. Choose a separating subfamily of $n-1$ queries. For each
query some pair is separated by that query alone in the subfamily,
since otherwise we could delete it. Draw these pairs as edges.
A cycle would give an alternative path between the endpoints of
one edge on which its query is constant, a contradiction. Thus
the edges form a tree, and each chosen query is constant on both
components of its own edge deletion, with different values on them.

Take an optimal dual packing. Summing the constraints for the chosen
queries counts each pair with multiplicity its tree distance.
Since the total weight is $n-1$, all positive weight is on edges,
each of weight one. Every additional nonconstant query must cut
exactly one edge and therefore duplicate its partition. Conversely,
unit weight on each edge proves $T=n-1$ for a tree.

A vertex of degree $\Delta$ and all its neighbors may each carry
weight one in \eqref{eq:lambda}, using the replies of the vertex.
Conversely each edge has a side of mass at most one. If the total
mass exceeds two, orient every edge toward its heavier side.
A sink exists because the graph is a finite tree. At this sink
every incident branch has mass at most one, as does the sink itself.
This gives the required upper bound, which also holds when the
total is at most two.
\end{proof}

\subsection{Equality and the four-point exception}\label{sec:four}
\begin{proof}[Proof of Theorem~\ref{thm:gain}]
If some triple is never separated by one query, weight its three
members one each. Choosing a majority reply on that triple gives
$\Lambda\ge3$. Consequently
\[
           2T/\Lambda\le 2(n-1)/3 .
\]
Equality requires $T=n-1$ and $\Lambda=3$. By Lemma~\ref{lem:tree}
this is precisely the path case for $n\ge3$.

If every triple is separated, for $n=3$ a single query identifies
the object. For $n\ge4$, Lemma~\ref{lem:triples} and $\Lambda\ge2$
give $2T/\Lambda\le n/2\le 2(n-1)/3$, with strictness in the
second inequality for $n>4$. The case $n=2$ is immediate.

It remains to describe equality for $n=4$ in the all-triples case.
It requires $T=\Lambda=2$. The heavy pairs in an optimal packing
form a perfect matching, say $\{1,2\},\{3,4\}$. No query can split
both pairs. Separating a triple containing one matched pair forces
the partition that splits it into singletons and keeps the other
pair together. Thus the two partitions
\[
                    1|2|34,\qquad 12|3|4
\]
are compulsory. Any other query must keep at least one pair intact.

Conversely take both partitions and any such additional queries.
Unit weight on the two matched pairs proves $T\ge2$, hence $T=2$.
If a feasible vector in \eqref{eq:lambda} had mass greater than two,
both compulsory queries would have to choose their two-element
classes, since a singleton has mass at most one. Each of the two
pairs would then have mass at most one by the other query, a
contradiction. Thus $\Lambda=2$, completing the classification.
\end{proof}

\lead{Counting the four-point families}
For each matching, the optional nonconstant partitions are the four
singleton tests and $12|34$, in the labeling above. Each is a
coarsening of a compulsory partition. The matching is unique,
since a compulsory partition for one matching splits both pairs
of either other matching. We obtain $3\cdot2^5=96$ labeled families
in addition to the $4!/2=12$ labeled paths. Up to relabeling, the
exceptions form \emph{twelve} classes. Indeed the counts of chosen
singleton tests in the two pairs form an unordered pair from
$\{0,1,2\}$, with repetition allowed. These six choices, together
with the presence or absence of $12|34$, completely determine the
class because both within-pair permutations and a swap of the pairs
are allowed.

\begin{corollary}\label{cor:four}
Every exceptional four-point family satisfies
$F_e=4e+2$ and $Q_e=2e+2$ for all integers $e\ge0$.
\end{corollary}
\begin{proof}
Each matched pair needs $2e+1$ separating calls in a fixed list,
and no call separates both. Repeating each compulsory test $2e+1$
times suffices. For the adaptive upper bound, keep only those two
tests and apply Theorem~\ref{thm:main} with $\Lambda=m=2$.
For the lower bound every first test preserves some matched pair.
Its common reply leaves both candidates with their full budgets.
At least $2e+1$ more calls are necessary. On separating calls the
adversary can alternate the two truthful replies for $2e$ calls,
answering all other calls truthfully for both.
\end{proof}

\section{Exact finite costs at unequal prices}\label{sec:weighted}
A query now costs $c_j>0$ and each wrong reply still consumes one
lie. Theorem~\ref{thm:buffer} gives $Q_e=eV(1)+O(1)$.
We compute the finite correction as well for two different families.

For a list of prices $w_1\ge\cdots\ge w_r>0$ set
\[
 S=\sum_i w_i,\qquad
 L=\max_{1\le i\le r}\left(2w_i+\sum_{j<i}w_j\right).
\]
\begin{lemma}\label{lem:order}
A separating set with these prices suffices at cost $S+eL$.
The indicated order minimizes the bound among all orders.
\end{lemma}
\begin{proof}
With $b$ lies still available, repeat the next query until one
reply occurs $b+1$ times. That reply is truthful. If $\ell$ other
replies occurred, update $b$ to $b-\ell$. Each stage terminates,
as at most $b$ replies can be false. For any order $u=(u_1,\ldots,u_r)$
of the prices put $L(u)=\max_i(2u_i+\sum_{j<i}u_j)$.
Writing $\ell_i$ for the losses at stage $i$, the total cost is
\[
 (e+1)S+\sum_i\ell_i\left(u_i-\sum_{j>i}u_j\right)\le S+eL(u).
\]
Indeed $\sum_i\ell_i\le e$ and the largest coefficient is
$L(u)-S\ge u_r>0$.
For adjacent prices $a<b$ following a prefix of price $P$, their
two terms in the maximum defining $L(u)$ have maximum $P+a+2b$.
After swapping, this becomes $P+\max(2b,b+2a)\le P+a+2b$.
All other terms are unchanged. Sorting therefore gives the minimum $L$.
\end{proof}

\subsection{Disjoint differences from one candidate}
Suppose $x_0,x_1,\ldots,x_r$ are distinct and
$E_i=D(x_0,x_i)$, $1\le i\le r$, are pairwise disjoint. Assume
that one cheapest query from each $E_i$ can be chosen so that
these $r$ queries separate all of $X$. Index them in nonincreasing
price order, with prices $w_i$. Reading individual coordinates of a
full product with at least two symbols per coordinate is one example.
For a full binary product at unit prices the costs are
$r(2e+1)$ and $r+(r+1)e$, already given by the bit bounds in
\cite[Theorems~2 and~4 in the linked version]{dgw}. The following
lower bound adapts their switch of replies to disjoint difference
sets and takes account of the order in which the sets are queried.

\begin{theorem}\label{thm:star}
Under these assumptions $F_e=(2e+1)S$ and $Q_e=S+eL$.
\end{theorem}
\begin{proof}
Each $E_i$ requires $2e+1$ calls in a fixed list, and repeating the
chosen representatives achieves this. Lemma~\ref{lem:order} gives the
adaptive upper bound. For the converse, follow the truthful path for
$x_0$. Each $E_i$ must occur at least $e+1$ times, or $x_i$ could
give that history. Reindex the types and their prices by the order
in which they reach $e+1$ calls on this path. Write $u_i$ for
the cheapest price in the $i$th set in this new order.

Fix $i$. Just before $E_i$ reaches that threshold, switch to the
truthful replies of $x_i$ on the next $e$ calls in $E_i$, replying
as $x_0$ everywhere else. Both $x_i$ and $x_0$ remain viable through
those calls and until a further call in $E_i$. On that further
call and on every subsequent call answer as $x_0$. All these calls are necessary since no query outside
$E_i$ distinguishes the pair. Every later type $E_j$ must occur at
least once on the entire path. If omitted, $x_j$ would agree with
$x_0$ on all queried labels. This forces cost at least
\[
 (e+1)\sum_{j<i}u_j+(2e+1)u_i+\sum_{j>i}u_j
          = S+e\left(2u_i+\sum_{j<i}u_j\right).
\]
Maximize over $i$ and apply Lemma~\ref{lem:order} to the induced order.
\end{proof}

\subsection{All singleton membership tests}
Let $X=\{1,\ldots,n\}$ and offer the singleton tests at prices
$0<c_1\le\cdots\le c_n$. Put
\[
 S=\sum_{i<n}c_i,\qquad
 L=\max_{1\le k<n}\left(c_k+\sum_{i=k}^{n-1}c_i\right).
\]
These are the previous quantities for the list $c_{n-1},\ldots,c_1$.
The extra test of object $n$ belongs to every difference set from
$n$. For $n\ge3$ the previous disjointness argument no longer
applies.

\begin{theorem}\label{thm:singleton}
For the singleton family,
\[
   Q_e=S+eL,\qquad F_e=\min\{(2e+1)S,\ (e+1)S+ec_n\}.
\]
\end{theorem}
\begin{proof}
In a fixed design the counts on every pair must sum to at least
$2e+1$. We may sort the counts in nonincreasing order.
Swapping an inversion preserves feasibility and cannot increase
cost since the prices are nondecreasing. If the last count is $b\le e$, the others must
all be at least $2e+1-b$, and these choices suffice. If all counts
exceed $e$, reducing the last to $e$ preserves feasibility. The cost is affine
in $b$ on $[0,e]$, giving the two endpoints.

Ignoring the last test gives the adaptive upper bound. For the lower
bound fix $k<n$ and put $I=\{k,\dots,n\}$. Answer negatively until
just two members $i,j$ of $I$ remain viable. Each negative reply
can eliminate at most one member. If the two survivors' past losses
are $a,b$, each eliminated member has required at least $e+1$ of
its tests, while the two survivors account for $a+b$ calls.

Keep these two viable for $2e-a-b$ more distinguishing calls.
Answer negatively on all other tests. On a distinguishing call
answer negatively if the tested survivor has any error left, and
positively otherwise, spending one of the other survivor's errors.
After the first positive reply only that other survivor can have
any reserve left. Thus at most $e$ positive replies have occurred
when both budgets are exhausted. The cost spent on the two
survivors' tests is at least $2e\min(c_i,c_j)$.

Let $U$ consist of objects below $k$ whose tests have never been
asked. All are still viable since they disagree only with positive
replies. For the rest of the play, restrict attention to $U\cup\{i,j\}$
and allow no further lies. Start a fresh count of tests at this node.
As long as two members are untested in this suffix, answer negatively.
Each reply rules out at most one of them. All but at most one must
therefore be tested anew. Even omitting the most expensive member,
this costs at least $\sum_{h\in U}c_h+\min(c_i,c_j)$ in the
worst case. Each $h<k$ outside $U$ has already cost at least $c_h$.
Adding the bounds gives
\begin{align*}
 Q_e&\ge\sum_{h<k}c_h+\sum_{h\in I}c_h-\max(c_i,c_j)
       +e\left(\sum_{h\in I}c_h-|c_i-c_j|\right)\\
    &\ge S+e\left(c_k+\sum_{h=k}^{n-1}c_h\right).
\end{align*}
The last inequality uses $\max(c_i,c_j)\le c_n$ and
$|c_i-c_j|\le c_n-c_k$. Maximizing over $k$ proves the formula.
\end{proof}

At unit prices this recovers the known value $n(e+1)-1$ \cite{fml}.
For prices $1,10,10$ the adaptive cost is $11+20e$.
This rules out a tempting extension of \eqref{eq:lambda}. Replace
the right side of query inequality $j$ by $c_j$ and cap $w_x$ by
$\max_{y\ne x}\min_{j\in D(x,y)}c_j$. The all-negative string
admits $(1,10,10)$, totaling $21$, although the slope is $20$.
The cost of separating the final pair depends on which candidates
remain.

\Needspace{13\baselineskip}
\section{Finite verification}\label{sec:checks}
The source includes a Python program using exact integer and rational
arithmetic. For unit prices it represents queries by nonconstant
partitions of labeled candidates. It enumerates candidate-weight
vertices for \eqref{eq:lambda} and pair-weight vertices for the dual
of \eqref{eq:t}. Independently, if $r_x$ counts tokens and
$r^{j,a}_x=\max(0,r_x-\mathbf1_{\{f_j(x)\ne a\}})$, it computes
the discrete value for $S=\{x:r_x>0\}$ with $|S|\ge2$ by
\[
   q(r)=\min_{j:\,|f_j(S)|\ge2}\left(1+\max_{a\in f_j(S)}q(r^{j,a})\right).
\]
Terminal cost is zero. It suffices to use queries splitting the
viable set, since otherwise the adversary can leave the state
unchanged. A reply unused by the viable rows debits them all,
so the adversary never needs it. Every retained transition
decreases the sum of the token counts.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Candidates & Separating families & Maximum $2T/\Lambda$ & Paths & Exceptions\\
\midrule
2 & 1 & 1 & 1 & 0\\
3 & 12 & $4/3$ & 3 & 0\\
4 & $16\,304$ & 2 & 12 & 96\\
\bottomrule
\end{tabular}
\end{center}
For $e=0,1,2,3$ we checked both bounds in Theorem~\ref{thm:main},
the integer bound in Lemma~\ref{lem:cover} and the costs in
Corollary~\ref{cor:four} where applicable. Fixed costs were obtained
by minimizing the integer multicover of pairs. We computed the two
fractional optima for every family. For the discrete games we
cached results after dropping coarsenings, leaving $1,5,308$
distinct families, respectively. A finer reply simulates a coarser
one without introducing extra lies. The maximum integer cover value
is unchanged as well. A string on the retained family extends by
simulated replies whose disagreement sets are contained in those
of the finer tests. Conversely, adding columns cannot increase the
minimum cover for a given string.

On the reduced families, we also checked all $25\,092$ combinations
of a family and a budget vector in $\{0,1,2\}^n$. This second
recursion includes replies unused by any viable candidate. We
evaluated $W$ independently on grids with denominators $1,2,3$.
These suffice for $n\le4$ by the determinant observation of
Section~\ref{sec:teach}. Indeed, bordering a zero-one matrix $M$
of order $n$ with a row and a column of ones and transforming the
interior to $1-2M_{ij}$ gives a sign matrix of absolute determinant
$2^n|\det M|$. Hadamard's inequality gives
$|\det M|\le(n+1)^{(n+1)/2}/2^n<4$ in this range.

For Example~\ref{ex:triangles} the costs $Q_e$ for $e=0,\ldots,4$
were $3,6,9,12,15$. For two to five objects we separately minimized
the fixed and adaptive costs for the full singleton family and the
same family with its most expensive test omitted. Nondecreasing
prices in $\{1,2,5\}$ and $e=0,1,2$ gave $312$ parameter cases.

To test the additional hypotheses of Theorem~\ref{thm:star},
we used $X=\{00,10,01,11,20\}$ with the two coordinate queries
and the indicators of first digit $1$, object $01$ and object $11$.
Taking $x_0=00,x_1=10,x_2=01$ gives $E_1=\{1,3\}$ and $E_2=\{2,4\}$.
Prices $(a,b,a+d,b+d,1)$ with $a,b\in\{1,2,5\}$,
$d\in\{0,1\}$ and $e\in\{0,1,2\}$ gave $54$ further cases.
These finite checks are independent of the proofs of the limits.

\Needspace{17\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{31\baselineskip}
\begingroup
\setlength{\bibsep}{6pt}

\endgroup
\end{document}